\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Uniform Bound for Sets Without Long Arithmetic Progressions},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Ind}{\mathbf 1}
\newcommand{\cU}{\mathcal U}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title{A Uniform Bound for Sets Without Long Arithmetic Progressions}
\author{Samuel Korsky}
\date{December 16, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent Let $r_k(N)$ be the largest size of a subset of $\{1,\ldots,N\}$ containing no $k$-term arithmetic progression. We prove that $r_k(N)\le 2N/(\log N)^{C^{-k}}$ for an absolute constant $C>1$. In particular, every subset of $[N]$ of fixed positive density contains an arithmetic progression of length at least $c\log\log\log N$ for all sufficiently large $N$, where $c>0$ is absolute. For each fixed number of colors this gives a triple exponential upper bound for the van der Waerden numbers.
\end{abstract}

\section{Introduction}

Write $[N]=\{1,\ldots,N\}$. If we choose half the integers in $[N]$, how long an arithmetic progression are we guaranteed to find? Let $r_k(N)$ be the largest size of a set $A\subseteq[N]$ containing no progression $a,a+d,\ldots,a+(k-1)d$ with $d>0$. Szemer\'edi's theorem asserts that $r_k(N)=o(N)$ for fixed $k$. We ask how quickly $k$ can grow with $N$ while this conclusion continues to hold. All logarithms are natural unless otherwise indicated.

\begin{theorem}\label{main}
There is an absolute constant $C>1$ such that for all integers $k,N\ge 3$,
\[
                            r_k(N)\le \frac{2N}{(\log N)^{C^{-k}}}.
\]
\end{theorem}

The dependence on $k$ gives the following answer to our opening question, even if we replace $1/2$ by any fixed positive density.

\begin{corollary}\label{length}
There is an absolute constant $c>0$ such that for every $0<\alpha\le 1$ and all sufficiently large $N$ depending on $\alpha$, every $A\subseteq[N]$ with $|A|\ge\alpha N$ contains an arithmetic progression of length at least $c\log\log\log N$.
\end{corollary}
\begin{proof}
More precisely, by Theorem~\ref{main} we have $r_k(N)\le\alpha N/2$ whenever
\[
                3\le k\le\frac{\log\log\log N-\log\log(4/\alpha)}{\log C}.
\]
For fixed $\alpha$ and large $N$, the integer part of the upper endpoint is at least $\log\log\log N/(2\log C)$.
\end{proof}

The density may also tend to zero. For instance, when $3\le k\le\log\log\log N/(2\log C)$ we have $C^k\le\sqrt{\log\log N}$. Thus
\[
                    r_k(N)\le 2N\exp\big(-\sqrt{\log\log N}\big).
\]

Let $w_q(k)$ be the least $N$ such that every $q$-coloring of $[N]$ contains a monochromatic $k$-term arithmetic progression. Van der Waerden~\cite{vdw} proved in 1927 that $w_q(k)$ is finite for all $q$ and $k$.

\begin{corollary}\label{colors}
There is an absolute constant $D>1$ such that for all $q\ge 2$ and $k\ge 3$,
\[
                             w_q(k)\le \exp\big(q^{D^k}\big).
\]
In particular, $w_q(k)\le\exp(\exp(\exp(O_q(k))))$ for each fixed $q$.
\end{corollary}
\begin{proof}
One color occurs at least $N/q$ times. For $N=\lceil\exp((4q)^{C^k})\rceil$, Theorem~\ref{main} gives $r_k(N)\le N/(2q)$. Increasing the absolute base from $C$ to $D$ absorbs the factor of $4$ and the rounding.
\end{proof}

\subsection{Background}

Erd\H{o}s and Tur\'an~\cite{et} introduced the extremal problem in 1936. Already for three terms there is a striking difference between the behavior of random sets and the largest examples. If we choose each integer independently with probability $N^{-1/2}$, the expected number of three-term progressions is of the same order as the expected size of the set. Yet Behrend~\cite{behrend} constructed sets of size $N\exp(-O(\sqrt{\log N}))$ containing none. In 1953 Roth~\cite{roth} proved that $r_3(N)=o(N)$ by finding a long arithmetic progression on which the density increases whenever the original set contains too few three-term progressions.

Szemer\'edi proved the corresponding result for four terms in 1969~\cite{sz4} and for arbitrary $k$ in 1975~\cite{sz}. Two years later Furstenberg~\cite{furstenberg} gave an ergodic proof. A central quantitative question remained. How large must $N$ be, as a function of both $k$ and $\alpha$, to guarantee a $k$-term progression in every set of density $\alpha$?

In 2001 Gowers~\cite{gowers} gave the first bounds of fixed tower height for this question. He used a family of uniformity norms to control the progression count and showed how a large norm of the balanced function of a set leads to a density increment on a long progression. To see the dependence on length, write $E_1(t)=2^t$ and $E_{j+1}(t)=2^{E_j(t)}$. Gowers's explicit two-color bound~\cite[Corollary 18.7]{gowers} is $E_5(k+9)$. Corollary~\ref{colors} gives $E_3(O(k))$. At the other end, OpenAI~\cite{oailower} recently proved that $w_2(k)>k^{ck}$ for some absolute $c>0$ and all sufficiently large $k$.

Much of the subsequent progress on $r_k(N)$ has concerned the rate of decay for fixed $k$. For three terms, Bloom and Sisask~\cite{bs} broke the logarithmic barrier, and Kelley and Meka~\cite{km} obtained $r_3(N)\le N\exp(-c(\log N)^\beta)$ for some $c,\beta>0$ and all sufficiently large $N$. Green and Tao~\cite{gt3} proved a polylogarithmic saving for four terms. For each fixed $k\ge 5$, Leng, Sah and Sawhney~\cite{lss} proved that for some $c_k>0$,
\[
                    r_k(N)\ll_k N\exp\big(-(\log\log N)^{c_k}\big).
\]

\subsection{Dependence on length and density}

In a recent preprint, OpenAI~\cite[Theorem 1.1]{oai} proved that for each fixed $k\ge 3$ there are positive constants $a_k,b_k,\varepsilon_k$ such that
\begin{equation}\label{oai}
                      r_k(N)\le a_k N\exp\big(-b_k(\log N)^{\varepsilon_k}\big).
\end{equation}
For fixed $k$ this is much stronger than Theorem~\ref{main}. For example, \eqref{oai} implies that a set of positive integers containing no $k$-term progression has a convergent sum of reciprocals. Indeed, the contribution of the interval $[2^j,2^{j+1})$ is at most $2^{-j}r_k(2^{j+1})$, and the resulting upper bounds are summable by~\eqref{oai}. The analogous series of upper bounds from Theorem~\ref{main} diverges.

To compare the dependence on $k$, let $0<\alpha\le 1/2$ and put $x=\log(1/\alpha)$. Each of the following conditions suffices for every set of density at least $\alpha$ to contain a $k$-term progression. We have rounded up the first bound slightly to use natural logarithms throughout.
\begin{align*}
 \text{Gowers~\cite[Theorem 18.2]{gowers}}\qquad &\log\log N\ge \exp\big(x E_2(k+9)\big),\\
 \text{OpenAI~\cite[Proposition 10.4]{oai}}\qquad &\log\log N\ge \log B_k+A_k\log(2+x),\\
 \text{Proposition~\ref{density} below}\qquad &\log\log N\ge C^k(\log 2+x).
\end{align*}
Here $A_k$ and $B_k$ may be taken to be at least one. OpenAI~\cite[Proposition 10.4]{oai} leaves their dependence on $k$ unspecified. With $k$ fixed, the three right hand sides grow exponentially, logarithmically and linearly in $x$, respectively. With the density fixed, the last bound has a different advantage. Increasing the desired length by one multiplies the required value of $\log\log N$ by an absolute constant. This is why the constant $c$ in Corollary~\ref{length} can be chosen independently of the density.

For colorings, substitute $x=\log q$. OpenAI's result gives $\log w_q(k)\ll_k(2+\log q)^{A_k}$, which is stronger as $q$ tends to infinity for fixed $k$. Corollary~\ref{colors} gives an explicit bound as $k$ tends to infinity, even when $q$ varies with $k$.

\subsection{Outline of the proof}

Suppose that $A$ has density $\alpha$ in an interval. If we divide its indicator by $\alpha$, we get a function of mean one, with values as large as $1/\alpha$. This presents a difficulty in counting progressions. Changing one of the $k$ factors in a count leaves $k-1$ other factors, each of which can cost us $1/\alpha$ in the error estimate.

We choose a long progression on which the density of $A$ times a small power of the logarithm of the length is maximal. On this progression we pass from a function very close to one to the normalized indicator in several steps. At first the functions are bounded by a number only slightly larger than one. We square this bound at each step and at the same time improve the accuracy with which the progression count is preserved. The cost of the steps forms a geometric series. Its sum gives the factor $\log(2/\alpha)$ in Proposition~\ref{density}.

The functions we use to compare the counts are weighted averages over cubes. In Section~\ref{sec:density} we deduce the main theorem from a partition result for these averages. In Section~\ref{sec:cubes} we prove the partition result assuming a lemma about large Fourier coefficients. The partitions consist of ordinary arithmetic progressions, with a lower bound on the length of every part.

The difficulty in the Fourier argument is to control many families of frequencies at the same time. If one refinement replaces a length $m$ by $m^\lambda$ with $0<\lambda<1$, then $J$ successive refinements give only $m^{\lambda^J}$. We need a loss in $\log\log m$ logarithmic in $J$. In Section~\ref{sec:lists} we treat all families and all coordinate directions in one induction. On a line the frequencies lie on a short list of affine graphs. To put these descriptions together we use a grid with three points in each coordinate. Two points determine an affine function, and the third lets us count how often the resulting function agrees with the given data. Sections~\ref{sec:graphs} and~\ref{sec:subdivision} prove the two ingredients of the induction.

\section{Counting progressions at several densities}\label{sec:density}

Write $R(m)=\log\log m$ for $m>1$. Averages and norms on finite sets use normalized counting measure unless otherwise specified.

\begin{proposition}\label{density}
There is an absolute constant $C>1$ such that if $k,N\ge 3$, $0<\alpha_0\le 1$ and
\begin{equation}\label{threshold}
                       R(N)\ge C^k\log(2/\alpha_0),
\end{equation}
then every subset of $[N]$ of density at least $\alpha_0$ contains a $k$-term arithmetic progression.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{density}]
If $A$ has positive density $\alpha_0$ and contains no such progression, then $\log(2/\alpha_0)>C^{-k}\log\log N$. Exponentiating gives $\alpha_0<2(\log N)^{-C^{-k}}$.
\end{proof}

\subsection{Averages over cubes}

Write $I_n=\{0,\ldots,n-1\}$. For $d\ge 0$ let $\cU_d(n)$ be the convex hull of the functions on $[n]$ of the form
\begin{equation}\label{cube}
             U(x)=\E_{a\in I_n^d}\left[w(a)
                   \prod_{0\ne\omega\in\{0,1\}^d}f_\omega(x+\omega\cdot a)\right].
\end{equation}
The weight $w$ and the functions $f_\omega$ are real, bounded in absolute value by one, and defined on all the required arguments. In particular, $w$ may depend on all the steps together. For example, at order two the three arguments in the product are $x+a_1$, $x+a_2$ and $x+a_1+a_2$. At order zero we have just the constants in $[-1,1]$. We call the members of $\cU_d(n)$ tests. They form a compact symmetric convex set.

\begin{lemma}\label{partition}
Let $d\ge 0$, $0<\epsilon\le 1/2$ and put
\[
                  H_d(\epsilon)=C_0^{d+1}\big((d+1)^2+\log(2/\epsilon)\big)
\]
for a sufficiently large absolute constant $C_0$. If $R(n)\ge 2H_d(\epsilon)$, then for every $U\in\cU_d(n)$ there is a partition of $[n]$ into arithmetic progressions, each of length at least $n^{\exp(-H_d(\epsilon))}$, and a function $S$ constant on each part with $\|U-S\|_1\le\epsilon$.
\end{lemma}

We prove Lemma~\ref{partition} in Section~\ref{sec:cubes}. To apply it repeatedly we need to know what happens to a test on a subprogression. In fact, if $P=x_0+s[m]\subseteq[n]$ with $s\ge 1$, then
\begin{equation}\label{restrict}
                         U(x_0+s\,\cdot)\in 2^d\cU_d(m).
\end{equation}
To see this, extend $w$ by zero and, for each $b\in I_m^d$, change variables $a=u+sb$ in~\eqref{cube}. Averaging over $b$ gives
\[
 U(x_0+sy)=\frac1{n^d}\sum_u \E_{b\in I_m^d}\left[w(u+sb)
           \prod_{\omega\ne 0}f_\omega\big(x_0+\omega\cdot u+s(y+\omega\cdot b)\big)\right].
\]
Each inner average is a test in $y$. Each coordinate of $u$ has at most $n+s(m-1)\le 2n$ possible values. This proves~\eqref{restrict} since the zero function is a test.

For functions on $[n]$ extended by zero to the integers, write
\[
       \Lambda(v_0,\ldots,v_{k-1})=\frac1{n^2}\sum_{x,t\in[n]}
                         \prod_{i=0}^{k-1}v_i(x+it),\qquad
       \Lambda(v)=\Lambda(v,\ldots,v).
\]
In particular we count only positive steps.

\begin{lemma}\label{count}
Let $d=k-1$ and suppose $|v_i|\le 1$ for all $i$. For any $0\le j<k$,
\[
       |\Lambda(v_0,\ldots,v_{k-1})|
         \le (8k)^2\left(\sup_{U\in\cU_d(n)}\left|\E_{[n]}\left[v_j U\right]\right|\right)^{1/2^d}.
\]
\end{lemma}
\begin{proof}
Choose a prime $4kn<p<8kn$ by Bertrand's postulate and extend the functions by zero to $G=\F_p$. Root the progression at its $j$th term, writing $u=v_j$ and enumerating the nonzero slopes $i-j$ as $c_1,\ldots,c_d$, with corresponding functions $g_1,\ldots,g_d$. Then
\[
          (n/p)^2\Lambda=\E_{x,t\in G}\left[u(x)\Ind_{[n]}(t)
                                    \prod_{\ell=1}^d g_\ell(x+c_\ell t)\right].
\]
There is no wraparound on the support of $u$ and $\Ind_{[n]}$.

At step $\ell$ condition on $x+c_\ell t$ and all the previous differences. Every copy of $g_\ell$ is then fixed. Cauchy--Schwarz removes those bounded factors and introduces a second point $(x+h_\ell,t-h_\ell/c_\ell)$ on the same line, with $h_\ell$ uniform. After $d$ steps we obtain
\[
 \big|(n/p)^2\Lambda\big|^{2^d}
       \le \E_{x,h}\left[u(x)w(h)\prod_{\omega\ne 0}u(x+\omega\cdot h)\right],
 \qquad
 w(h)=\E_t\left[\prod_{\omega\in\{0,1\}^d}\Ind_{[n]}
                   \left(t-\sum_{\ell=1}^d\omega_\ell h_\ell/c_\ell\right)\right].
\]
Here $x,t\in G$ and $h\in G^d$. The average in $h$ multiplying $u(x)$ restricts to a test on $[n]$. Indeed we may take $h=z+a$ with $z$ uniform in $G^d$ and $a$ independently uniform in $I_n^d$. For fixed $z$ absorb the translates into the functions in~\eqref{cube}. Since $u$ vanishes off $[n]$, averaging in $x$ over $G$ contributes a further factor $n/p\le 1$, proving the result.
\end{proof}

\subsection{Choosing the progression and the density bounds}

Assume~\eqref{threshold} and let $A_0\subseteq[N]$ have density at least $\alpha_0$. Write $d=k-1$ and set
\[
            \tau=\frac1{1000k^2},\qquad H=D_0^k,\qquad
            \lambda=\frac{\tau}{H}
\]
for a sufficiently large absolute $D_0$ depending on $C_0$. We may take $C$ so large that $C^k\ge 10/\lambda$ for all $k\ge 3$. Choose a progression $P$ of length at least three in $[N]$ maximizing
\[
                        \frac{|A_0\cap P|}{|P|}(\log |P|)^\lambda .
\]
Identify $P$ with $[n]$ in increasing order, let $A$ be the image of $A_0\cap P$, and set $\alpha=|A|/n$ and $F=\Ind_A/\alpha$. Comparing $P$ first with $[N]$ and then with its subprogressions gives $\alpha\ge\alpha_0$,
\[
        R(n)\ge R(N)-\lambda^{-1}\log(1/\alpha_0)
               \ge 9\lambda^{-1}\log(2/\alpha_0),
        \qquad
        \E_Q\left[F\right]\le \exp\big(\lambda(R(n)-R(|Q|))\big)
\]
for every progression $Q\subseteq[n]$ of length at least three.

Put $b_i=2^i$, $M_i=\exp(\tau b_i)$, and take $h$ least with $M_h\ge 2/\alpha$. Then $F\le M_h$ and $R(n)\ge 4Hb_h$, since $\tau b_h<2\log(2/\alpha)$. The bounds we use are
\begin{equation}\label{caps}
             \E_Q\left[F\right]\le M_i\qquad\text{if}\qquad R(|Q|)\ge R(n)-Hb_i,
                  \qquad 0\le i<h .
\end{equation}
Thus $M_0$ is close to one, $M_{i+1}=M_i^2$, and the permitted loss in $R$ doubles at each step.

\subsection{Comparing successive functions}

For any prescribed sequence of tests we can take means of $F$ on successively finer partitions. Two successive means give exactly the same average against any function constant on the coarser partition. Minimax lets us use this observation to find one sequence that works for all tests, in the spirit of the separation arguments in~\cite{gowerstransfer}.

\begin{lemma}\label{chain}
Put $\eta_i=\exp(-20k\,2^d b_i)$. There are functions $g_0,\ldots,g_h=F$ of mean one on $[n]$ with $0\le g_i\le M_i$ and
\[
              \left|\E\left[(g_{i+1}-g_i)U\right]\right|\le M_{i+1}\eta_i
                       \qquad(0\le i<h,\ U\in\cU_d(n)).
\]
\end{lemma}
\begin{proof}
Let $\mathcal G$ be the set of sequences with the stated means, bounds and endpoint. For $g\in\mathcal G$ and $U_0,\ldots,U_{h-1}\in\cU_d(n)$ consider
\begin{equation}\label{game}
                         \sum_{i=0}^{h-1}
                     \frac{\E\left[(g_{i+1}-g_i)U_i\right]}{M_{i+1}\eta_i}.
\end{equation}
It suffices to find $g\in\mathcal G$ for which~\eqref{game} is at most one for every choice of tests. Indeed, take all but one test zero and use either sign for the remaining test. Both sets of choices are compact and convex, and the expression is affine in either choice with the other fixed. By the finite-dimensional minimax theorem we may therefore fix the tests first and find a sequence $g$ for those tests.

Starting with $[n]$, construct successively finer partitions $\mathcal P_0,\ldots,\mathcal P_{h-1}$ into progressions. At stage $i$, on each current part apply Lemma~\ref{partition} to $2^{-d}U_i$ in the coordinates of that part, using~\eqref{restrict} and accuracy $2^{-d}\eta_i^2$. This gives an approximation $S_i$ to $U_i$ constant on $\mathcal P_i$ with $\|U_i-S_i\|_1\le\eta_i^2$.

Each refinement decreases $R$ of the length by at most
\[
                H_d(2^{-d}\eta_i^2)
                   = C_0^{d+1}\big((d+1)^2+(d+1)\log 2+40k\,2^d b_i\big)
                   \le Hb_i/2
\]
by the choice of $D_0$. Since $\sum_{j=0}^i b_j<2b_i$, every part of $\mathcal P_i$ meets the length condition in~\eqref{caps}. The bound $R(n)\ge 4Hb_h$ ensures that Lemma~\ref{partition} applies at every step.

Let $g_i$ be the mean of $F$ on each part of $\mathcal P_i$ and put $g_h=F$. These choices meet the bounds by~\eqref{caps}. On every part of $\mathcal P_i$ both $g_i$ and $g_{i+1}$ have the same mean as $F$, by nesting. Consequently
\[
           \left|\E\left[(g_{i+1}-g_i)U_i\right]\right|
             =\left|\E\left[(g_{i+1}-g_i)(U_i-S_i)\right]\right|
             \le M_{i+1}\eta_i^2 .
\]
Thus~\eqref{game} is at most $\sum_{i<h}\eta_i<1$, as desired.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{density}]
Take the functions of Lemma~\ref{chain}. Since $g_0$ has mean one and is at most $e^\tau$,
\[
                        \|g_0-1\|_1=2\E\left[(g_0-1)_+\right]\le 4\tau .
\]
Changing the $k$ factors one at a time costs at most $4k e^{k\tau}\tau$ in passing from $\Lambda(\Ind_{[n]})$ to $\Lambda(g_0)$. Moreover $\Lambda(\Ind_{[n]})\ge 1/(16k)$ by taking $x\le n/2$ and $t\le n/(2k)$, since $n\ge 2k$.

Next pass from $g_i$ to $g_{i+1}$ one factor at a time. Divide all factors, including the difference, by $M_{i+1}$ and apply Lemmas~\ref{count} and~\ref{chain}. We obtain
\[
      |\Lambda(g_{i+1})-\Lambda(g_i)|
          \le k(8k)^2 M_{i+1}^k\eta_i^{1/2^d}
          \le 64 k^3 e^{-19k b_i}.
\]
Summing gives $\Lambda(F)\ge 1/(16k)-4k e^{k\tau}\tau-128k^3 e^{-19k}>0$. This yields a progression in $A$ and hence in $A_0$.
\end{proof}

\section{Partitioning an interval for a cube average}\label{sec:cubes}

Let $p$ be prime and write $G=\F_p$, $e_p(x)=\exp(2\pi i x/p)$ and $|x|_p=\min_{a\in\Z}|x/p-a|$ using any integer representative of $x$. We use the Fourier transform
\[
                       \widehat f(v)=\E_{x\in G}\left[f(x)e_p(-vx)\right].
\]
A progression in $G$ is a set $x_0+s I_m$ with $s\ne 0$ and $1\le m\le p$. A \emph{box} is a product of progressions with a common nonzero step. Its width is the shortest side length. Different boxes of a partition may have different steps.

For real functions $f_\omega:G\to[-1,1]$ indexed by $\omega\in\{0,1\}^t$ write
\begin{equation}\label{family}
            A_h(x)=\prod_{\omega\in\{0,1\}^t} f_\omega(x+\omega\cdot h),
                    \qquad h\in G^t .
\end{equation}
Here we include the vertex at zero. We need a common progression on which the phases associated to many large Fourier coefficients vary little.

\begin{lemma}\label{phase}
Let $t\ge 0$, $b\ge 2$ and suppose we are given at most $e^b$ families $A_{j,h}$ of the form~\eqref{family}. Put $H_*=C_1^{t+1} b$ for a sufficiently large absolute constant $C_1$. If $R(p)\ge 2H_*$, there is a partition of $G^t\times G$ into boxes $B\times Y$ of width at least $p^{\exp(-H_*)}$ with the following property. Call $h\in B$ bad for this box if, for some $j,v$ and $y,y'\in Y$,
\[
           |\widehat{A_{j,h}}(v)|\ge e^{-b}\qquad\text{and}\qquad |(y-y')v|_p>e^{-b}.
\]
Then the average of the proportions of bad $h$ in the boxes, weighted by box size, is at most $e^{-b}$. For $t=0$ the set $B$ consists of the empty tuple.
\end{lemma}

We prove Lemma~\ref{phase} in Section~\ref{sec:lists}. The following observation lets us use the step of a box on the original interval of integers.

\begin{lemma}\label{step}
Let $p<4(d+1)n$ and suppose $B\times Y$ has width $W$ and step $s$ in $G$. Put $L=\lfloor\sqrt W/(20(d+1))\rfloor$ and assume $L\ge 1$. There is a positive integer $\Delta$ such that we can partition $[n]$ into ordinary progressions $I$ of step $\Delta$ and lengths between $2L$ and $4L$ with $I-I\subseteq Y-Y$ modulo $p$. We can also partition each side of $B$ into progressions of step $\Delta$ modulo $p$ and lengths between $L$ and $2L$.
\end{lemma}
\begin{proof}
Among $0,s,\ldots,\lfloor\sqrt W\rfloor s$ two points are at circular distance at most $p/\sqrt W$. Taking their difference with the appropriate sign gives $0<|a|\le\sqrt W$ and $as=\Delta$ modulo $p$, with $1\le\Delta\le p/\sqrt W$. Splitting $[n]$ into residue classes modulo $\Delta$ gives strings of length at least $\lfloor n/\Delta\rfloor\ge 5L$. Split the indices on each side of $B$ into residue classes modulo $|a|$, reversing the strings if $a<0$. These have length at least $\lfloor\sqrt W\rfloor$. Cut the strings to the indicated lengths, distributing the remainders among the pieces. Finally $4L|a|<W$, so all differences in each $I$ occur in $Y-Y$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{partition} assuming Lemma~\ref{phase}]
We induct on $d$. For $d=0$ the test is constant. Suppose $d\ge 1$, put $t=d-1$ and write $U$ as a convex combination of averages~\eqref{cube}. We use the last step of each cube to produce a Fourier sum. Once this sum is nearly constant on a progression, it can be absorbed into the weight of a cube of order $t$. This reduction is related to~\cite[Proposition 17.7]{gowers}.

Choose a prime $2(d+1)n<p<4(d+1)n$. Extend each weight by zero to $G^d$ and regard the other functions as functions on $G$, filling in unused values with zero. All arguments in~\eqref{cube} lie between $1$ and $(d+1)n$, so there is no ambiguity. Write $U=(p/n)^d U_0$ on $[n]$, where $U_0$ uses uniform averages over $G^d$ with the same convex coefficients.

Consider a single term, splitting its steps as $(h,z)\in G^t\times G$. Set
\[
       K_h(x)=\prod_{\omega\ne 0}f_{\omega,0}(x+\omega\cdot h),
       \qquad A_h(x)=\prod_{\omega} f_{\omega,1}(x+\omega\cdot h)
\]
with $\omega\in\{0,1\}^t$. The term is $\E_h\left[K_h(x)P_h(x)\right]$, where
\begin{equation}\label{ph}
       P_h(x)=\E_z\left[w(h,z)A_h(x+z)\right]
             =\sum_v\widehat{w(h,\cdot)}(-v)\widehat{A_h}(v)e_p(vx).
\end{equation}
The sum of the absolute values of the coefficients is at most one by Cauchy--Schwarz and Parseval.

We first replace the convex combination by a short average which we can use on any box chosen later. Put
\[
       B_d=(4(d+1))^d,\qquad \eta=\epsilon/(100B_d),\qquad
       J=\lceil\eta^{-2}\rceil,\qquad b=10\log(2J/\eta).
\]
Independently $J$ times, choose a term according to its convex coefficient and a uniform translate $u_j\in G^t$. Replace $h$ in the chosen term by $h+u_j$, absorbing the translates into the vertex functions and the weight. Denote the resulting functions by $K_{j,h},P_{j,h},A_{j,h}$. For fixed $x,h$, the mean over the $J$ samples of $K_{j,h}(x)P_{j,h}(x)$ has expectation $U_0(x)$ and variance at most $1/J$. Averaging over $h,x$ gives a choice with
\[
       \E_h\left[E(h)\right]\le\eta,\qquad
       E(h)=\left\|U_0-\E_{j\in[J]}\left[K_{j,h}P_{j,h}\right]\right\|_{L^1([n])}.
\]
The random translates matter here. Even after fixing $h$, the point $h+u_j$ is uniform in $G^t$.

Apply Lemma~\ref{phase} to the $J$ families $A_{j,h}$. By averaging with box sizes as weights we can choose one box $B\times Y$ of width $W$ with
\[
                     \E_{h\in B}\left[E(h)+2\Ind_{\rm bad}(h)\right]
                         \le\eta+2e^{-b}.
\]
Use Lemma~\ref{step} and choose one subbox $h_0+\Delta V$ of $B$ retaining this bound, where $V=\prod_{\nu=1}^t I_{\ell_\nu}$ with $L\le\ell_\nu\le 2L$. We check the length hypotheses at the end.

In~\eqref{ph} keep only frequencies with $|\widehat{A_{j,h}}(v)|\ge e^{-b}$, writing $P^0_{j,h}$ for the resulting sum. It is real by conjugate symmetry and bounded by one. Parseval gives
\[
        \|P_{j,h}-P^0_{j,h}\|_{L^2(G)}^2
           \le e^{-2b}\sum_v|\widehat{w_j(h,\cdot)}(-v)|^2\le e^{-2b}.
\]
The $L^1([n])$ error of this truncation is therefore at most $\sqrt{p/n}\,e^{-b}$. For each progression $I$ from Lemma~\ref{step} pick $x_I\in I$. On $I$ approximate $U_0(x)$ by
\begin{equation}\label{freeze}
          \E_{j\in[J],\,v\in V}\left[
                P^0_{j,h_0+\Delta v}(x_I) K_{j,h_0+\Delta v}(x)\right].
\end{equation}
For good $h$ replacing $x$ by $x_I$ in the truncated sum costs at most $2\pi e^{-b}$, by the coefficient sum bound and $I-I\subseteq Y-Y$. For bad $h$ it costs at most two. The estimate for $E(h)$ is an average over the whole interval $[n]$. We can use it here because the subbox was chosen once for all $I$. Thus the total $L^1([n])$ error is at most
\[
                  \eta+(2+\sqrt{p/n}+2\pi)e^{-b}\le 2\eta .
\]

Write $I=x_0+\Delta[\ell]$. In the coordinates $x=x_0+\Delta y$, the arguments in $K_{j,h_0+\Delta v}$ become
\[
                   x_0+\omega\cdot h_0+\Delta(y+\omega\cdot v).
\]
The first factor in~\eqref{freeze} is a bounded weight in $v$ alone for each $j$. Since $V\subseteq I_\ell^t$, extending the weight by zero shows that~\eqref{freeze} belongs to $(\ell^t/|V|)\cU_t(\ell)$, with $\ell^t/|V|\le 4^t$. We can now apply induction on each $I$ with accuracy
\[
                        \epsilon'=\epsilon/(4B_d 4^t).
\]
After multiplying back by $(p/n)^d\le B_d$, the total error is at most $B_d(2\eta+4^t\epsilon')\le\epsilon$.

Finally, both $b$ and $\log(2/\epsilon')$ are $O((d+1)^2+\log(2/\epsilon))$ with absolute implied constants. Thus, writing $H=H_d(\epsilon)$, we can take $C_0$ large enough that $H_*=C_1^d b$ and $H_t(\epsilon')$ are each at most $H/4$. Lemma~\ref{phase} applies and gives $R(W)\ge R(n)-H/4$. Since $R(n)\ge 2H$, we have $L\ge W^{1/4}$ and hence $R(\ell)\ge R(n)-H/4-\log 4$. This verifies the induction hypothesis and gives $R$ of every final length at least $R(n)-H$. Translating back from the coordinates on $I$ preserves ordinary progressions.
\end{proof}

\section{From affine functions on lines to lists on boxes}\label{sec:lists}

For a tuple $\mathbf f=(f_\omega)_{\omega\in\{0,1\}^d}$ as in~\eqref{family}, put
\[
                         D_{\mathbf f}(h,v)=|\widehat{A_h}(v)|^2 .
\]
By Parseval $\sum_v D_{\mathbf f}(h,v)\le 1$. Thus at any fixed $h$ at most $1/\gamma$ frequencies satisfy $D_{\mathbf f}(h,v)\ge\gamma$. We seek a list of polynomials in $h$ whose values include all these frequencies for most $h$. The polynomials will be \emph{multi-affine}, meaning of degree at most one in each variable separately.

We first give a way to assemble such a list from affine descriptions in each coordinate direction. We then use the argument simultaneously for all the families in Lemma~\ref{phase}.

\subsection{Interpolation on a grid}

Consider first a function on part of a two-dimensional grid. Suppose we have three rows and three columns with all nine values present, and that on each of these rows and columns the three values agree with an affine function. The upper left $2\times 2$ square determines the bottom right value. Interpolate along the first two rows to find the first two entries of the third column, then interpolate down that column. The affine functions on different parallel lines can be completely different. The next lemma counts how often we can perform this interpolation when we have several possible affine functions on each line.

\begin{lemma}\label{grid}
Let $d,M\ge 1$ be integers, $X=X_1\times\cdots\times X_d\subseteq G^d$ and $\mathcal R\subseteq X\times G$. Suppose that on every line parallel to a coordinate axis all entries of $\mathcal R$ lie on the graphs of at most $M$ affine functions of that coordinate. The functions may differ from line to line. For $0<\delta\le 1$ set
\[
                    \kappa=\delta^{3^d}M^{-2d3^{d-1}}.
\]
If every $|X_i|\ge 2d/\kappa$, then a list of at most $2M/\kappa$ multi-affine polynomials covers all entries except over at most $\delta|X|$ inputs. Here a polynomial covers $(x,v)$ if it takes the value $v$ at $x$.
\end{lemma}
\begin{proof}
As long as the uncovered entries project onto at least $\delta|X|$ inputs, choose one uncovered value $f(x)$ at each such input. Let $S$ be the resulting domain. Give each $x\in S$ one label in $[M]$ for each direction, choosing an affine function on the corresponding line that gives $f(x)$. We only compare labels on the same line and in the same direction.

Choose three independent uniform values in each coordinate, with replacement. We claim that with probability at least $\kappa$ the entire grid lies in $S$ and on every grid line the three labels for its direction agree.

Start with a single random point and replace one coordinate at a time by three independent choices. Let $p_i$ be the probability that after the first $i$ replacements all points belong to $S$ and the label conditions hold in the first $i$ directions. Thus $p_0\ge\delta$. To pass from $i-1$ to $i$, fix the random choices in every coordinate except $i$. For one choice of coordinate $i$, group the successful slices according to the vector of their $3^{i-1}$ labels in direction $i$. If these groups have probabilities $a_1,\ldots,a_l$, then the conditional probability of success for all three choices is
\[
              \sum_{j=1}^l a_j^3\ge M^{-2\cdot 3^{i-1}}\left(\sum_{j=1}^l a_j\right)^3 .
\]
Averaging and using convexity gives $p_i\ge M^{-2\cdot 3^{i-1}}p_{i-1}^3$, which proves the claim.

The probability that the first two choices coincide in some coordinate is at most $\sum_i |X_i|^{-1}\le\kappa/2$. On a successful grid without such coincidences, the values on the first two choices in every coordinate determine a unique multi-affine polynomial by ordinary linear interpolation, one coordinate at a time. The line conditions show, by the same successive interpolation, that this polynomial agrees with $f$ on all $3^d$ positions. In particular it agrees at the point formed by the third choices.

The polynomial is determined by the first two choices alone. We can assign the zero polynomial if these choices do not allow interpolation. Since the third choices give an independent uniform point of $X$, we can fix the first two choices so that the polynomial covers at least $\kappa|X|/2$ previously uncovered entries. Add it to the list and remove those entries. There are at most $M|X|$ entries to start with, so at most $2M/\kappa$ steps suffice.
\end{proof}

\subsection{Two ingredients}

Write $B(S,\rho)=\{x\in G:|sx|_p\le\rho\text{ for all }s\in S\}$ for the Bohr set associated to $S\subseteq G$. A partial graph over $G^d$ contains at most one value at each input. Its density is the density of its domain in $G^d$.

\begin{lemma}\label{filter}
Let $d\ge 1$, write $h=(z,x)\in G^{d-1}\times G$, and let $T$ be a partial graph of density at least $\beta>0$ with $D_{\mathbf f}(z,x,v)\ge\gamma>0$ on $T$. Put $P=\lceil(2/(\beta\gamma))^{C_2}\rceil$ for a sufficiently large absolute constant $C_2$. If $p\ge P$, there is a subgraph of $T$ of density at least $1/P$ and a collection of at most $P$ pairs $(\mathbf f_i,a_i)$, with $\mathbf f_i$ of dimension $d-1$ and $a_i\in G$, having the following property. Write
\[
                       S_z=\bigcup_i \{a_i+v:D_{\mathbf f_i}(z,v)\ge 1/P\}.
\]
On each line with $z$ fixed and each progression $J$ with $J-J\subseteq B(S_z,1/P)$, the subgraph agrees with an affine function of $x$ on $J$.
\end{lemma}

The pairs $(\mathbf f_i,a_i)$ are common to all $z$. By permuting coordinates we can take any direction for $x$. We prove this lemma in Section~\ref{sec:graphs}.

\begin{lemma}\label{subdivide}
Let $K\ge 2$, $q\ge 1$, $0<\xi\le 1$ and $D=C_3 K(K+\log(2q))$ for a sufficiently large absolute constant $C_3$. Suppose $q$ multi-affine polynomials are given on a box of width $m$ in at most $K$ variables, where
\[
                       R(m)\ge D+\log(1+\log(1/\xi)).
\]
The box can be partitioned into boxes of width at least $m^{\exp(-D)}$ on each of which every polynomial $\mu$ has oscillation at most $\xi$, meaning $|\mu(u)-\mu(v)|_p\le\xi$ for any two points $u,v$ of the same part.
\end{lemma}

Section~\ref{sec:subdivision} contains the proof. We will use this lemma to make the condition on $J-J$ in Lemma~\ref{filter} hold for many lines at once.

\subsection{One induction for all the directions}

Gowers~\cite[Theorem 16.2 and Lemma 16.8]{gowers} uses lists of functions on boxes and treats several graphs by successive refinement. Here we allow different families to depend on different subsets of the coordinates. This makes it possible to pass to lower dimension in all directions together.

\begin{proposition}\label{lists}
Let $K\ge 2$, $0\le d\le K$ and $b\ge 2+\log K$. For each of at most $e^b$ tuples $\mathbf f_j$ of dimension $d$, choose a set $\mathcal I_j\subseteq[K]$ of $d$ coordinates. For $h\in G^K$ let $h_{\mathcal I_j}$ be its projection onto these coordinates. Put
\[
                     H=A^{d+1} K^2 b,\qquad Q=\exp(A^{d+1}b)
\]
for a sufficiently large absolute $A$. If $R(p)\ge 2H$, there is a partition of $G^K$ into boxes of width at least $p^{\exp(-H)}$ with the following property. On each box and for each $j$ there is a list of at most $Q$ multi-affine polynomials in the coordinates $\mathcal I_j$ alone. Apart from a common exceptional set of at most $e^{-b}p^K$ points $h$, these lists cover every $v$ with $D_{\mathbf f_j}(h_{\mathcal I_j},v)\ge e^{-b}$, simultaneously for all $j$.
\end{proposition}

\begin{proof}
We induct on $d$ with the ambient dimension $K$ fixed. For $d=0$ list the at most $e^b$ eligible frequencies for each tuple as constants.

For each tuple $j$ and each of its $d$ directions, start with the relation of all entries satisfying the threshold in the statement, on its $d$ coordinates. Write $x$ for the chosen coordinate and $z$ for the others. As long as the remaining entries project onto at least $e^{-4b}p^d$ inputs, choose one remaining entry above each such input. Apply Lemma~\ref{filter} with $\beta=e^{-4b}$ and $\gamma=e^{-b}$, record the resulting subgraph, and delete just its entries. Since each step removes at least $p^d/P$ entries and there are at most $e^bp^d$ initially, we record at most $M=\lceil P e^b\rceil$ graphs. Exclude the inputs of the remaining entries. Pulled back to $G^K$ and summed over tuples and directions, these exceptions have density at most $e^b d e^{-4b}\le e^{-2b}$.

Collect all the auxiliary tuples of Lemma~\ref{filter} for every recorded graph, each using the coordinates of its own $z$. Since $P,M\le e^{O(b)}$, there are at most $e^b d M P\le e^{cb}$ of these tuples for an absolute $c\ge 2$, which we take large enough that $e^{-cb}\le 1/P$. Apply induction once with parameter $cb$ to this whole collection. The additional exceptional density is at most $e^{-cb}$. On each resulting box apply Lemma~\ref{subdivide} with tolerance $1/P$ to all polynomials
\[
                              x\big(a_i+\mu(z)\big)
\]
from the auxiliary lists and their respective translates in Lemma~\ref{filter}. They are multi-affine since $\mu$ is independent of the omitted coordinate $x$. Empty collections require no subdivision.

Fix a resulting box and a tuple $j$. Project the nonexceptional points of this box onto the coordinates $\mathcal I_j$, keeping all the eligible entries at these projected inputs. On any line in direction $x$ which meets this relation, choose one nonexceptional point above the line. At its $z$ the auxiliary lists cover the frequencies needed for every $S_z$ in that direction after translation. If $J$ is the side in coordinate $x$, oscillation of the displayed polynomials gives $J-J\subseteq B(S_z,1/P)$ for the whole line. Thus each recorded graph on the line agrees with an affine function. Only the coordinates in $\mathcal I_j$ enter this argument, so taking the projection preserves the line descriptions.

We have now obtained the line condition of Lemma~\ref{grid} in every direction, with at most $M$ affine functions on a line. The lemma with $\delta=e^{-3b}$ now gives the required lists on the projected box. The relative size of the new exceptional set is unchanged when we pull it back to the box, since each projected point has the same number of preimages. Summing over the tuples costs at most another $e^{-2b}$ of the box. Adding the volumes of these errors over all boxes gives total exceptional density at most $3e^{-2b}\le e^{-b}$.

We check the parameters. The induction subtracts at most $cA^d K^2 b$ from $R(p)$. Each auxiliary list has at most $\exp(cA^d b)$ terms, so the logarithm of twice the number of polynomials in the subdivision is $O(A^d b)$ when the collection is nonempty. Lemma~\ref{subdivide} therefore costs $O(A^d K^2 b)$ in $R$, including its extra size requirement. All implied constants are independent of $A,d,K$. Finally Lemma~\ref{grid} gives
\[
              \log(2M/\kappa)=O(d3^d b),\qquad
              \log(2d/\kappa)=O(d3^d b).
\]
Taking $A$ sufficiently large makes the total loss in $R$ at most $H$, the list size at most $Q$, and the minimum side length at least $2d/\kappa$, since its double logarithm is at least $H$. The initial bound also gives $p\ge P$ and verifies the induction hypothesis. This proves the proposition.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{phase}]
Apply Proposition~\ref{lists} with $d=t$, $K=\max(2,t+1)$ and parameter $2b+\log K$, using the first $t$ coordinates for every tuple. Call the next coordinate $y$. On each resulting box apply Lemma~\ref{subdivide} to all polynomials $y\mu(h)$ from the lists with tolerance $e^{-b}$. The logarithm of twice the number of polynomials, when nonempty, is $O(A^{t+1}(2b+\log K))$. Thus the two losses in $R$ and the extra size requirement are together at most $C_1^{t+1}b$ for a sufficiently large absolute $C_1$.

If any point of a line with $h$ fixed is nonexceptional, then every frequency with $|\widehat{A_{j,h}}(v)|\ge e^{-b}$ equals some $\mu(h)$ on that box. The polynomial $\mu$ ignores $y$, so the oscillation bound holds on the entire line. Every bad line in the box is therefore entirely exceptional. Summing with box sizes as weights gives the claimed bound. When $t=0$, fix the extra unused coordinate by averaging and take the induced partition on the $y$ coordinate.
\end{proof}

\section{Selecting affine graphs on parallel lines}\label{sec:graphs}

It remains to prove Lemmas~\ref{filter} and~\ref{subdivide}. In this section we prove the first, following the idea of selection by trigonometric weights in~\cite[Lemmas 15.5 and 15.6]{gowers}. We need a selection that works on many parallel lines with the same auxiliary tuples.

\subsection{A local consequence of agreement between sums}

Let $b(x,u)\ge 0$ on $G^2$ with $w(x)=\sum_u b(x,u)\le 1$. In this subsection we average in the first coordinate and sum in the second. Thus the mass of $b$ is $\E_x\left[\sum_u b(x,u)\right]$ and
\[
                     (b*c)(x,u)=\E_y\left[\sum_v b(y,v)c(x-y,u-v)\right].
\]
Write $b^{*l}$ for the $l$-fold convolution. For a set $T\subseteq G^2$ let $b_T=b\Ind_T$ and put
\begin{equation}\label{energies}
          D=\E_s\left[\sum_u b_T^{*4}(s,u)^2\right],\qquad
          F=\E_s\left[\sum_{u\ne v} b^{*4}(s,u)b^{*4}(s,v)\right].
\end{equation}
These quantities count weighted pairs of four-term sums with the same first coordinate. The first counts agreements in the second coordinate using only points in $T$. The second counts disagreements using all points. We can thus use the full weight to find the relevant frequencies while insisting that the final graph lie in $T$.

\begin{lemma}\label{local}
Suppose $D>0$ and $F\le 10^{-8}D$. Put $\eta=10^{-8}D$ and $S=\{s:|\widehat w(s)|\ge\eta\}$. There is a subset of $T$ of $b$-mass at least $D/3$ which agrees with an affine graph on every progression $J$ satisfying $J-J\subseteq B(S,\eta^6)$. The affine function may depend on $J$.
\end{lemma}

\begin{proof}
The proof has two steps. First we predict the second coordinate of a pair sum from its first coordinate in several different ways. Comparing two predictions will show that the change in the second coordinate depends only on the change in the first. We will then fix one of the two summands.

Use the notation
\[
          \mu=b*b,\qquad \mu_T=b_T*b_T,\qquad
          h(x)=\sum_u\mu(x,u)=(w*w)(x),\qquad q=h*h .
\]
Convolutions on $G$ use normalized measure. Both $h$ and $q$ are bounded by one. We use pairs of points because $h$ is nearly invariant under shifts from $B(S,\eta)$. Indeed, if $t$ is such a shift, then
\[
             \|h(\cdot+t)-h\|_1\le \|h(\cdot+t)-h\|_2\le 10\eta .
\]
By Parseval the square of the last norm is $\sum_s|\widehat w(s)|^4|e_p(st)-1|^2$. On $S$ use $|e_p(st)-1|\le 2\pi\eta$, and off $S$ use $|\widehat w(s)|^2\le\eta^2$, recalling that $\sum_s|\widehat w(s)|^2\le 1$. The same translation bound holds for $q$ by convolution.

Choose a set of shifts $B\subseteq B(S,\eta)$ such that
\begin{equation}\label{overlap}
                 |B\cap(B+v)|\ge 0.9|B|\qquad(v\in B(S,\eta^6)).
\end{equation}
Here are the details. We have $|S|\le\eta^{-2}$ and $B(S,\eta/2)$ has density at least $(\eta/4)^{|S|}$. For the latter bound, divide the circle into $\lceil 2/\eta\rceil$ equal arcs for each frequency and take differences from one point in a largest class of identical arc choices. Divide $[\eta/2,\eta]$ into $\lceil\eta^{-4}\rceil$ equal intervals. Since $\eta\le 10^{-8}$, some two consecutive endpoint sizes of the Bohr sets have ratio at most $1.1$, by the density lower bound. Take $B$ to be the larger set. The smaller lies in the intersection in~\eqref{overlap} since the interval length is at least $\eta^6$.

For each $s$ choose $\psi(s)$ maximizing $b^{*4}(s,\cdot)$. Since the sum of the squares on this fiber is at most $q(s)b^{*4}(s,\psi(s))$, we have
\[
           \E_s\left[q(s)\sum_{u\ne\psi(s)}b^{*4}(s,u)\right]\le F.
\]
Expand $b^{*4}=\mu*\mu$ and, for each first coordinate $y$ of the second pair sum, choose a single second coordinate $\phi(y)$ minimizing the error. The minimum is at most the weighted average over that fiber when $h(y)>0$. When $h(y)=0$ the choice is immaterial. Thus
\begin{equation}\label{prediction}
      \E_{x,y}\left[\sum_u \mu(x,u)h(y)q(x+y)
                   \Ind_{\{u\ne\psi(x+y)-\phi(y)\}}\right]\le F .
\end{equation}
We will use many translates of this one prediction of $u$.

For $t\in B$ put
\[
       E_y(t)=\E_x\left[\sum_u\mu(x,u)q(x+y)
                  \Ind_{\{u\ne\psi(x+y+t)-\phi(y+t)\}}\right],\qquad
       m_T(y)=\E_x\left[\sum_u\mu_T(x,u)q(x+y)\right].
\]
With $t=0$, inequality~\eqref{prediction} says that $\E_y\left[h(y)E_y(0)\right]\le F$. For $t\in B$ change variables from $y$ to $y+t$ in the average. The factors $h(y)$ and $q(x+y)$ become $h(y-t)$ and $q(x+y-t)$, respectively. Replacing these two factors in turn costs at most $10\eta$ each, since $\sum_u\mu(x,u)=h(x)\le 1$. Hence
\[
                \E_y\left[h(y)E_y(t)\right]\le F+20\eta\le 21\eta .
\]
Also $\E_y\left[h(y)m_T(y)\right]\ge D$, by expanding one copy of $b_T^{*4}$ in~\eqref{energies} and bounding the other by $q$. Hence we can fix $y$ with
\begin{equation}\label{choosey}
          m_T(y)\ge D/2,\qquad \E_{t\in B}\left[E_y(t)\right]\le 10^{-4}m_T(y).
\end{equation}
Indeed, the two exclusions remove at most $D/2$ and $10^4\cdot 21\eta$ from the average of $h(y)m_T(y)$.

Put $m=\E_x\left[h(x)q(x+y)\right]\ge m_T(y)$. Call a shift $t\in B$ good if $E_y(t)\le 0.01m$. At least $99$ percent of the shifts are good. Also, by~\eqref{choosey}, the set $W$ of pairs $(x,u)$ satisfying
\begin{equation}\label{agree}
                         u=\psi(x+y+t)-\phi(y+t)
\end{equation}
for at least $99$ percent of $t\in B$ has $\mu_T$-mass at least $D/3$. In fact the weight $\mu_T(x,u)q(x+y)$ of pairs outside $W$ has mass at most $0.01m_T(y)$, and $q\le 1$.

For two good shifts $t,t+v$, subtract the predictions~\eqref{agree}. With probability at least $0.98$ for $s$ of density $\nu(s)=h(s-y)q(s)/m$ we have
\[
                   \psi(s+t+v)-\psi(s+t)=\phi(y+t+v)-\phi(y+t).
\]
This follows by taking $s=x+y$ and summing out $u$ in the two error bounds. For any $a\in B(S,\eta)$, translation by $a$ changes $\nu$ by at most $20\eta/m<0.01$ in $L^1$. Thus $\psi(s+v)-\psi(s)$ equals the same right hand side with probability at least $0.97$.

By~\eqref{overlap} every $v\in B(S,\eta^6)$ occurs as such a difference of good shifts. The right hand side is uniquely determined by $v$, since two different values cannot both have probability greater than $1/2$ under the same distribution $\nu$. Denote it by $c(v)$. If $v,w,v+w$ are in this smaller Bohr set, the three identities for the increments of $\psi$ at $(s,v)$, $(s+v,w)$ and $(s,v+w)$ hold simultaneously for some $s$, by the same translation estimate and the union bound. Adding them gives $c(v+w)=c(v)+c(w)$.

Now take $(x,u),(x',u')\in W$ with $v=x'-x\in B(S,\eta^6)$. By~\eqref{overlap} we can choose good $t,t+v$ such that~\eqref{agree} holds at $(x',u')$ with shift $t$ and at $(x,u)$ with shift $t+v$. The arguments of $\psi$ coincide. Hence
\[
                        u'-u=\phi(y+t+v)-\phi(y+t)=c(v).
\]
Since $\mu_T=b_T*b_T$ and $b_T$ has mass at most one, we can fix one summand so that the other summands in $T$ giving a sum in $W$ have $b$-mass at least $D/3$. Their differences obey the same rule. On a progression of step $s_0$ as in the statement, additivity gives $c(js_0)=jc(s_0)$ for $0\le j<|J|$. This proves the affine description, including uniqueness at equal inputs since $c(0)=0$.
\end{proof}

\subsection{One trigonometric weight for every line}

\begin{proof}[Proof of Lemma~\ref{filter}]
Fix $z$ and put $g(x,v)=D_{\mathbf f}(z,x,v)$. Factor $A_{z,x}(y)=L_z(y)R_z(y+x)$ where
\[
             L_z(y)=\prod_\omega f_{\omega,0}(y+\omega\cdot z),
              \qquad R_z(y)=\prod_\omega f_{\omega,1}(y+\omega\cdot z).
\]
Write $\Delta_t f(y)=f(y)f(y+t)$. Expanding the square and summing in $v$ gives
\[
                    \sum_v g(x,v)e_p(tv)=
                               \E_y\left[\Delta_t L_z(y)\Delta_t R_z(y+x)\right].
\]
Taking the Fourier transform in $x$, and normalizing the two-variable transform by $p^{-2}$, yields
\begin{equation}\label{symmetry}
             p\widehat g(s,-t)=
                     \overline{\widehat{\Delta_t L_z}(s)}\,
                                  \widehat{\Delta_t R_z}(s).
\end{equation}
Thus $\max|\widehat g|\le 1/p$ and $\sum_{s,t}|\widehat g(s,t)|\le 1$ by Cauchy--Schwarz and Parseval in $s$ for each $t$.

Let $T_z$ be the graph on this line and $n_z=|T_z|$. Write $E_4(T_z)$ for the number of ordered pairs of four-term sums in $T_z$ agreeing in both coordinates. By Fourier inversion, convexity and character orthogonality on $G^2$,
\[
       (\gamma n_z)^8\le\left(\sum_{T_z}g\right)^8
             \le\sum_\chi|\widehat g(\chi)|\left|\sum_{T_z}\chi\right|^8
             \le p E_4(T_z).
\]
Consequently the quantity $D$ in~\eqref{energies} for the weight $g$ and set $T_z$ is at least $\gamma^8 p^{-7}E_4(T_z)\ge \gamma^{16}(n_z/p)^8$. Its mean over $z$ is at least $\omega=(\beta\gamma)^{16}$, since $\E_z\left[n_z/p\right]\ge\beta$.

We will make disagreements rare compared to these agreements. Put $M=\lceil 10^{12}/\omega\rceil$, assume $p\ge M^{12}$, and write
\[
           \mathcal K(y)=\frac1{M^2}\left|\sum_{r=0}^{M-1}e_p(ry)\right|^2
                   =\sum_{|j|<M} w_j e_p(jy),\qquad
           w_j=M^{-1}(1-|j|/M).
\]
The coefficients are nonnegative and sum to one. Choose independent uniform $t,a\in G$ and use the same weight on each line,
\[
                         b_z(x,v)=g(x,v)\mathcal K(tv+ax).
\]
Let $D_z,F_z$ be the quantities in~\eqref{energies} for $b_z,T_z$. We claim that, averaging over $z,t,a$,
\begin{equation}\label{filtermeans}
                  \E\left[D_z\right]\ge 2^{-8}\omega M^{-7},
                     \qquad \E\left[F_z\right]\le M^{-8}+p^{-1}.
\end{equation}

To verify this, write $\sigma=(1,1,1,1,-1,-1,-1,-1)$. Both expressions average the eight inputs $x_i$ uniformly subject to $\sigma\cdot x=0$ and sum the $v_i$ with the product weights. Expanding the eight kernels, the term with indices $j=(j_i)$ survives averaging in $t,a$ precisely when $j\cdot x=j\cdot v=0$. All surviving coefficients are nonnegative.

For $D_z$ we also have $\sigma\cdot v=0$, so every $j=r\sigma$ with $|r|\le M/2$ survives. These terms have combined coefficient at least $M(2M)^{-8}$. For $F_z$ we have $\sigma\cdot v\ne 0$, so the only surviving multiple of $\sigma$ is zero, of coefficient $M^{-8}$. For each other $j$, the equation $j\cdot x=0$ holds on exactly a fraction $1/p$ of the inputs with $\sigma\cdot x=0$. The sum over the $v_i$ of the product of the original weights is at most one for every $x$, since $\sum_v g(x_i,v)\le 1$. Summing with the kernel coefficients, which total one, bounds the remaining contribution by $1/p$. This proves~\eqref{filtermeans}.

Put $d_0=2^{-10}\omega M^{-7}$. By~\eqref{filtermeans}, $\E\left[D_z-10^8 F_z\right]\ge 2d_0$. Since $D_z\le 1$, we can fix $t,a$ such that on at least a fraction $d_0$ of the lines we have $D_z-10^8 F_z\ge d_0$. On each of those lines Lemma~\ref{local} gives a subgraph of input density at least $d_0/3$, since $b_z\le 1$.

It remains to identify the Bohr sets. By~\eqref{symmetry} the marginal $w(x)=\sum_v b_z(x,v)$ satisfies
\[
          \widehat w(s)=\sum_{|j|<M}w_j
                  \overline{\widehat{\Delta_{jt} L_z}(s-ja)}
                            \,\widehat{\Delta_{jt} R_z}(s-ja).
\]
If $|\widehat w(s)|\ge\eta_0=10^{-8}d_0$, then some first factor has magnitude at least $\eta_0$. Its square in absolute value is $D_{\mathbf f_j}(z,s-ja)$ for the tuple $\mathbf f_j=(\Delta_{jt} f_{\omega,0})_\omega$. These tuples and the translates $ja$ are independent of $z$.

The selected subgraphs have combined density at least $d_0^2/3$. Since $D_z\ge d_0$ on each retained line, the translated spectra just found contain the set $S$ in Lemma~\ref{local} and the permissible radius there is at least $\eta_0^6$. Taking $C_2$ sufficiently large ensures $P\ge\max(M^{12},3/d_0^2,\eta_0^{-6})$, since each quantity is bounded by a fixed power of $2/(\beta\gamma)$. This covers the prime size, number of tuples, density, spectral threshold and radius in the statement.
\end{proof}

\section{Simultaneous subdivision of boxes}\label{sec:subdivision}

It remains to prove Lemma~\ref{subdivide}. Polynomial subdivision is used in~\cite[Corollary 5.11 and Lemma 16.1]{gowers}. For related simultaneous approximation results see Green and Tao~\cite[Appendix A]{gt2} and Leng, Sah and Sawhney~\cite[Proposition 2.2 and Lemma 2.3]{lss}. We give the details to keep track of the degree as well as the number of polynomials. The main point is that at any one stage all the leading coefficients are multiplied by the same power of a common step.

Write $e(t)=\exp(2\pi i t)$ and let $\|t\|$ be the distance from $t\in\R$ to the nearest integer.

\begin{lemma}\label{weyl}
Let $j\ge 1$ and let $P$ be a real polynomial of degree at most $j$ with coefficient $\beta$ at degree $j$. There is an absolute constant $C_4$ such that if
\[
         \left|\E_{n\in[T]}\left[e(P(n))\right]\right|\ge\sigma>0,\qquad
         T\ge U=(2/\sigma)^{C_4^j},
\]
then some integer $1\le v\le U$ satisfies $\|v\beta\|\le UT^{-j}$.
\end{lemma}
\begin{proof}
We first record an elementary observation. Suppose at least $\rho T$ integers $h\in[T]$ satisfy $\|h\lambda\|\le\epsilon$, where $T\ge 100/\rho^2$ and $\epsilon\le\rho^2/100$. Two such integers differ by some $1\le t\le 2/\rho$. Put $\kappa=\|t\lambda\|\le 2\epsilon$. If $\kappa>0$, all the good $h$ satisfy $\|h\kappa\|\le t\epsilon$. Counting visits of $h\kappa$ to the intervals of radius $t\epsilon$ about the integers gives
\[
        \rho T\le(T\kappa+2)(1+2t\epsilon/\kappa)
                  \le 0.08\rho T+8\epsilon/(\rho\kappa).
\]
Consequently $\|t\lambda\|\le 20\epsilon/(\rho^2T)$, also true for $\kappa=0$.

For $j=1$ the result follows from the geometric sum formula. For $j\ge 2$ expand the square of the exponential sum according to the gap $h$ between the two indices. Since
\[
      \sigma^2 T^2\le T+2\sum_{h=1}^{T-1}
                      \left|\sum_{n=1}^{T-h} e(P(n+h)-P(n))\right|,
\]
at least $\sigma^2 T/8$ gaps give inner sums of magnitude at least $\sigma^2 T/8$. On each of these intervals the length is at least $\sigma^2T/8$ and the coefficient at degree $j-1$ is $jh\beta$. With $V=(16/\sigma^2)^{C_4^{j-1}}$, induction and the pigeonhole principle give a single $v_0\le V$ such that
\[
       \|hv_0 j\beta\|\le V(8/\sigma^2)^{j-1}T^{-(j-1)}
       \quad\text{for at least }\rho T\text{ gaps},\qquad
       \rho=\sigma^2/(8V).
\]
Apply the observation with $\lambda=v_0j\beta$ and take $v=tv_0j$. For instance $C_4=1000$ makes $U\ge(100jV(8/\sigma^2)^j)^{10}$ for $j\ge 2$. This ensures both size conditions in the observation, the induction hypothesis and the asserted bounds on $v$ and $\|v\beta\|$.
\end{proof}

\begin{lemma}\label{simultaneous}
Let $\gamma\in\R^q$, $q\ge 1$, $1\le j\le K$, and $0<\epsilon\le 1/2$. There is an absolute constant $C_5$ such that if
\[
                        \log T\ge C_5^K q^2\log(2q/\epsilon),
\]
some integer $1\le n\le T$ satisfies $\max_{\ell\le q}\|n^j\gamma_\ell\|\le\epsilon$.
\end{lemma}
\begin{proof}
We give a dimension reduction argument. If the multiples $n^j\gamma$ miss a small neighborhood of the origin modulo $\Z^q$, a trigonometric polynomial concentrated at the origin detects a nearly integral linear relation. After passing to multiples of a suitable integer we can make the relation exact, at a small cost in the final error.

Take $T$ integral by rounding down and increasing $C_5$. Put
\[
                     H=\lceil(100q/\epsilon)^{10}\rceil,\qquad
                     A=H^{q C_6^K},
\]
where $C_6$ is a sufficiently large absolute integer. Start with $\beta=\gamma$ and $X=T$. At a general stage we have linearly independent integer rows $a_1,\ldots,a_l$ with entries of absolute value at most $H$ such that $a_i\cdot\beta=0$ exactly. Initially there are no rows. If $l=q$, then $\beta=0$ and we are done at this stage.

Assume $X\ge A^6$. If some $n\in[X]$ satisfies $\max_\nu\|n^j\beta_\nu\|\le\epsilon/2$, stop. Otherwise consider
\[
                    K_H(x)=\prod_{\nu=1}^q
                          \left(\frac{1+\cos(2\pi x_\nu)}{2}\right)^H .
\]
Its Fourier coefficients are nonnegative, supported on integer vectors with entries of magnitude at most $H$, and sum to one. The constant coefficient is at least $(2H+1)^{-q}$, since the central binomial coefficient is largest in each factor. At each sampled point $x=n^j\beta$ some $\|x_\nu\|>\epsilon/2$. The inequality $|\sin(\pi u)|\ge 2\|u\|$ therefore gives
\[
               K_H(n^j\beta)\le e^{-H\epsilon^2}
                          <\tfrac12(2H+1)^{-q}.
\]
Every frequency in the real span of the existing rows contributes its full coefficient to the average over $n\in[X]$. The remaining terms must cancel at least half the constant coefficient. Hence there is an integer row $a$ outside that span, with entries of magnitude at most $H$, such that
\[
           \left|\E_{n\in[X]}\left[e(n^j a\cdot\beta)\right]\right|
                           \ge \tfrac12(2H+1)^{-q}.
\]
By Lemma~\ref{weyl}, choosing $C_6$ sufficiently large, there are integers $1\le v\le A$ and $b$ with
\begin{equation}\label{nearrelation}
                           |v a\cdot\beta-b|\le AX^{-j}.
\end{equation}

Choose a nonsingular $(l+1)$-column minor of the matrix with rows $a_1,\ldots,a_l,a$. The cofactors of its last row, extended by zeros in the other columns and with sign chosen appropriately, give an integer vector $w$ satisfying
\[
            a_i\cdot w=0\ (1\le i\le l),\qquad
            a\cdot w=m>0,\qquad m,\ \|w\|_\infty\le q!H^q\le A .
\]
Set
\[
         r=mv,\qquad \beta'=r^j\beta-r^{j-1}(v a\cdot\beta)w,\qquad
         X'=\lfloor X/A^5\rfloor .
\]
All the previous rows and the new row $a$ annihilate $\beta'$ exactly. Moreover $r\le A^2$, so $n=rn'\le X$ whenever $n'\le X'$. By~\eqref{nearrelation} the difference between $(rn')^j\beta$ and $(n')^j\beta'$ is within
\[
             (n')^j r^{j-1} AX^{-j}\|w\|_\infty
                        \le A^{-3j}\le\epsilon/(2q)
\]
in supremum norm of the integer vector $(n')^j r^{j-1}bw$. A solution for the new vector thus lifts to the original one with just this additional error.

There are at most $q$ reductions, each keeping $X'\ge X/A^6$. The assumed bound on $\log T$ ensures $T\ge A^{6(q+1)}$ by taking $C_5$ large enough. Hence every reduction is available, and the total error upon lifting is at most $\epsilon/2$ in addition to the final $\epsilon/2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{subdivide}]
Use index coordinates starting at zero on the sides of the box. We remove the terms of total degree $j$ in the order $j=K,K-1,\ldots,1$. At each stage the remaining polynomials are multi-affine of degree at most $j$ in the current coordinates. The terms already removed contribute a bounded error on the current box and all its subsets.

Let $m_0$ be the current width. There are at most $q2^K$ coefficients of degree $j$ over all the polynomials. Divide integer representatives of these coefficients by $p$ and apply Lemma~\ref{simultaneous} with
\[
          T=\lfloor\sqrt{m_0}\rfloor,\qquad
          \epsilon=m_0^{-2K\tau},\qquad \tau=C_7^{-K}(2q)^{-3}.
\]
Choose $C_7$ so large that $C_5^K(q2^K)^2\,2K\tau\le 1/10$. Thus the part of the required lower bound for $\log T$ involving $\log(1/\epsilon)$ is at most $(\log m_0)/10$. We check the remaining size requirements below. If there are no coefficients at this degree, take the multiplier to be one.

Split the indices on each side into residue classes modulo the resulting common multiplier $n\le T$. Each string has length at least $\lfloor\sqrt{m_0}\rfloor$. Cut these strings into lengths between $m_0^\tau$ and $3m_0^\tau$, distributing any remainder among the pieces. The step is multiplied by the same nonzero $n$ in every coordinate. In the new index coordinates, a coefficient of total degree $j$ is multiplied by $n^j$, since the terms of higher degree have already been removed. The new coefficients of degree $j$ thus have size at most $\epsilon$ in $|\cdot|_p$. Dropping all terms of degree $j$ costs at most
\[
                        2^K(3m_0^\tau)^j\epsilon
                            \le 6^K m_0^{-K\tau}
\]
pointwise per polynomial. We keep every lower degree term, including those introduced by the changes of origin.

For completeness, at every stage $\tau\log m_0\ge\tau^K\log m$, and the final log width is at least $\tau^K\log m$. Since $K\log(1/\tau)=O(K(K+\log(2q)))$, we can choose $C_3$ in the definition of $D$ so that
\[
                    \tau^K\log m\ge e^{D/2}(1+\log(1/\xi)).
\]
This ensures $\epsilon\le 1/2$, $\log T\ge 0.4\log m_0$ and
\[
               C_5^K(q2^K)^2\log(2q2^K)\le 0.1\log m_0 ,
\]
which completes the check of Lemma~\ref{simultaneous}. It also ensures that the integer cuts are possible and that twice the sum of the discarded errors is at most
\[
                     2K6^K\exp(-K\tau^K\log m)\le \xi.
\]
Only constant polynomials remain, so the original polynomials have oscillation at most $\xi$ on every final box. The final width is at least $m^{\exp(-D)}$, as required.
\end{proof}

\end{document}